\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[margin=1.03in]{geometry}
\usepackage{graphicx,xcolor}
\definecolor{linkblue}{RGB}{20,65,110}
\usepackage[unicode,colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\hypersetup{pdftitle={A counterexample to Cook's conjecture under rigid motions},pdfauthor={Adam Henriksson}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem*{problem}{Cook's conjecture, rigid interpretation}
\newcommand{\R}{\mathbb R}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\FrustumTetrahedra}{(A_1,A_2,A_3,B_3),\qquad (A_1,A_2,B_2,B_3),\qquad (A_1,B_1,B_2,B_3)}
\newcommand{\DetourKnots}{(-1,-1),\quad (0,- \delta),\quad (1,0),\quad (2,2)}
\newcommand{\DetourDeltaMax}{\frac{1}{2}}

\title[A counterexample to Cook's conjecture under rigid motions]{A counterexample to Cook's conjecture under rigid motions}
\author{Adam Henriksson}
\date{November 12, 2026 (version 4)}

\begin{document}
\begin{abstract}
We construct a tame unknot of positive volume such that every finite collection of pairwise disjoint rigid copies is link-homotopic to an unlink. In particular, three congruent copies cannot form the Borromean rings. This disproves Cook's conjecture when the components may be moved by isometries without scaling. We also show that, for any two prescribed embedded circles, there is a nonplanar tame unknot that cannot form the Borromean rings with them. The prescribed pair may be two unit circles. The construction uses compact sets that meet every curve in a given family and an iteration of small ambient deformations. The accompanying programs check the local geometric formulas, and a separate Lean formalization proves the geometric theorems and the obstruction for an explicit Borromean model.
\end{abstract}
\maketitle

\section*{Introduction}

Three round circles cannot form the Borromean rings, by a theorem of Freedman and Skora \cite{FreedmanSkora}. Matthew Cook asked whether this is the only obstruction: can any other triple of unknotted simple closed curves be arranged as the Borromean rings \cite{Cook}? As Howards observes, the word ``arranged'' leaves open whether scaling is allowed. His Theorem~2.5 gives an affirmative answer for polygonal unknots when independent scaling is allowed, while Conjecture~3.1 predicts a counterexample without scaling \cite{Howards}. We prove the latter by constructing a curve for which every finite disjoint collection of rigid copies is link-homotopically trivial.

\begin{problem}
Any three prescribed unknotted simple closed curves in $\R^3$, at least one of which is not a round circle, admit independent rotations and translations producing a disjoint link ambiently isotopic to the Borromean rings.
\end{problem}

A tame embedded circle is one carried to a polygonal circle by a homeomorphism of $\R^3$. An unknot is ambiently isotopic to a round circle. We allow all Euclidean isometries, including reflections, so the result also applies to rotations and translations. A link homotopy keeps distinct components disjoint while allowing each component to cross itself. We use PL for piecewise linear.

\begin{theorem}\label{thm:congruent}
There is a tame unknot $K\subset\R^3$ of positive three-dimensional Lebesgue measure such that every finite collection of pairwise disjoint isometric copies of $K$ is link-homotopic to an unlink. In particular three congruent copies of $K$ cannot form the Borromean rings.
\end{theorem}

The positive volume makes $K$ nonplanar and forces infinite length. Tameness is a topological condition and imposes no length bound. Thus Theorem~\ref{thm:congruent} answers Howards' existence question in the category of tame unknots, but does not provide a smooth or rectifiable counterexample. Positive measure is essential to the close-placement argument below; whether a counterexample can have finite length remains open here. The planar and scaling questions in \cite[Conjecture~3.2 and Question~3.3]{Howards} also remain outside the scope of this construction. Osgood's positive-area Jordan curve \cite{Osgood} is a classical example of the distinction between topological and metric regularity; our construction requires positive three-dimensional measure and an additional linking property.

Every stage of the construction contains the same positive-volume Cantor set $E$. A volume estimate shows that some nearby copies already meet on $E$. For the other nearby copies, we construct a compact set that meets them all and deform the stage curve to pass arbitrarily close to this set. Iterating these deformations forces any copies that come sufficiently close at one stage to intersect in the limit. The estimates also give a link homotopy for every finite family whose limiting copies stay disjoint.

The second result concerns curves chosen in advance. Fix a finite list of embedded circles in $\R^3$; one may also include all round circles with radii in a fixed band $[a,A]\subset(0,\infty)$. A \emph{test curve} is a rigid copy of a listed circle or a round circle from this band. Here an embedded circle means a topological embedding of $S^1$. Let $D_*$ be the largest test diameter: the maximum of the listed diameters and, if the band is included, $2A$. The empty family is permitted, with $D_*=0$.

\begin{theorem}\label{thm:block}
Let $P_0$ be a polygonal embedded circle, and let $M\subset P_0$ be a finite set containing two points at distance greater than $D_*$. Given $b_0>0$, there is a compactly supported ambient homeomorphism $H$ fixing $M$ with the following properties, where $K=H(P_0)$.
\begin{enumerate}
\item Every test curve at distance at most $b_0$ from $P_0$ meets $K$.
\item If a finite union $U$ of test curves is disjoint from $K$, the parametrizations of $P_0$ and $K$ given by the identity and $H$ are homotopic in $\R^3\setminus U$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:cook}
For any two prescribed embedded circles in $\R^3$, there exists a nonplanar tame unknot $K$ such that no pairwise disjoint rigid copies of $K$ and the two prescribed circles form the Borromean rings. In particular, the prescribed pair may be any two tame unknots, including two unit circles.
\end{corollary}

\begin{proof}
Take a polygonal unknot $P_0$ with four noncoplanar marked points, two farther apart than $D_*$. For example, a sufficiently large dilation of the quadrilateral with successive vertices $0,e_1,e_2,e_3$ bounds the embedded disc formed by the two triangles sharing the diagonal from $0$ to $e_2$, and is therefore unknotted. Take $b_0\ge\diam P_0$. If a finite union $U$ of test curves misses $K$, part~1 puts $U$ outside the closed ball of radius $\diam P_0$ about any point of $P_0$. Thus $P_0$ contracts in $\R^3\setminus U$, and part~2 gives a contraction of $K$. The marked points ensure nonplanarity. Since $H$ is compactly supported, Alexander's trick \cite{Alexander} makes $K$ an unknot.

In a putative Borromean placement, apply the inverse of the motion of $K$ to the whole link. The two other components form a union $U$ as above, so $K$ contracts to a point in its complement. The Borromean placement itself implies that $U$ is a two-component unlink. By an ambient isotopy put $U$ into two round circles in disjoint balls, carrying the point along. Move the point in their complement to a third disjoint ball and expand it to a small circle there. This gives a link homotopy from the putative Borromean link to an unlink, contrary to Milnor's triple linking obstruction, recalled in Section~\ref{sec:link-obstruction}.
\end{proof}

Howards records a candidate due to Jason Cantarella consisting of two round circles and a nonplanar unknot \cite[Sec.~3]{Howards}. Corollary~\ref{cor:cook} constructs an example for any prescribed pair, including two unit circles. It does not decide whether Cantarella's particular proposed curve is a counterexample.

The construction of the sets that meet the test curves is related to earlier work on large orthogonal projections. Borsuk constructed a simple arc whose projection onto every plane has interior \cite{Borsuk}. Cobb constructed a Cantor set in $\R^3$ whose projections onto all planes have topological dimension one \cite{Cobb}. Frolkina studies projection dimensions of arbitrary compacta under typical ambient homeomorphisms, with consequences for the tameness and wildness of Cantor sets \cite{Frolkina}. Here we need a compact set that meets every member of a prescribed family of curves, together with ambient deformations that bring a single curve close to that set.

In the polygonal category, Howards' Theorem~2.6 gives rigid placement whenever all three prescribed curves are polygonal unknots and at least two are planar \cite{Howards}.

\section{The blocking sets}\label{sec:blocking}

A blocking set for a family of curves is a compact set meeting every curve in the family. We construct one away from the current curve $P$, as an intersection of nested unions of small disjoint balls. These balls will later allow us to bring $P$ arbitrarily close to the blocking set by ambient deformations.

For nonempty compact sets $A,B\subset\R^3$, write $\dist(A,B)=\min\{|a-b|:a\in A,\ b\in B\}$. We denote Hausdorff distance by $d_{\mathrm H}$. When a parametrized curve appears in a distance or intersection expression, we mean its image.

Let $P$ be a tame embedded circle and $b>0$. Parametrize each prescribed curve by an embedding of $\R/\mathbb Z$, equipped with normalized Lebesgue measure $\lambda$. Use the usual parametrization of round circles by radius and an isometry applied to the unit circle. In this section $\mathcal F$ is any compact family of these parametrized curves, obtained from a finite list and, optionally, a radius band. Every member has distance at most $b$ from $P$, and no member is contained in $P$.

The family for Theorem~\ref{thm:block} consists of all test curves at distance at most $b$ from a polygonal $P$ with $\diam P>D_*$. It is compact. Indeed, for a prescribed parametrization $\gamma$ and an isometry $x\mapsto Rx+v$ in this family, some $t$ and $p\in P$ give $|R\gamma(t)+v-p|\le b$, whence
\[
 |v|\le b+\max_{p\in P}|p|+\max_t|\gamma(t)|.
\]
The last term has a uniform bound for the finite list and the radius band. The orthogonal matrices and allowed radii range over compact sets, and the distance condition is closed.

No test curve in this family is contained in $P$. Indeed, a proper subset of an embedded circle is contained in the complement of a point, which is an open interval, and cannot itself be an embedded circle. Equality with $P$ is excluded by the diameter inequality. The family for Theorem~\ref{thm:congruent} will instead use $P$ as its sole prescribed curve and exclude an open set of isometries.

Assume $\mathcal F$ is nonempty. For every $f\in\mathcal F$, some parameter has distance from $P$ strictly between $0$ and $3b/2$. If the minimum is positive, a minimizing parameter works. If the minimum is zero, use noncontainment and the intermediate value theorem. A small parameter interval and a positive distance margin persist in a uniform neighborhood of $f$. A finite subcover yields $\ell,\tau>0$ such that
\begin{equation}\label{eq:annulus}
\lambda\{t:\tau\le \dist(f(t),P)\le 3b/2-\tau\}\ge\ell
\qquad(f\in\mathcal F).
\end{equation}
These constants are allowed to depend on $P$, $b$, and the test family.

\subsection{Coordinate levels of zero parameter measure}

We need coordinate planes to remove uniformly little of each test curve when the boxes are separated. We therefore construct a smooth diffeomorphism $F=\id+G$ of $\R^3$ with arbitrarily small $\Lip G$ such that every coordinate level of $F$ has zero parameter measure on each $f\in\mathcal F$. The curves themselves need only be continuous. Nine sample points suffice because a rigid motion, a level value and a radius have at most eight continuous parameters; degree eight allows independent interpolation at these nine points.

Fix a coordinate $i$ and consider the space of real polynomials $q$ of degree at most eight, of dimension $N$. Evaluation at any nine distinct points $u_j$ is onto $\R^9$. For each $j$ take the product over the other eight points of affine functions equal to one at $u_j$ and zero at the designated other point.

Fix nine distinct times $t_j$ on a prescribed curve, and let $u_j$ be the images under a common rigid motion. For round circles include a positive radius as an additional variable. The nine equations
\[
  (u_j)_i+q(u_j)=c \qquad(1\le j\le 9)
\]
have surjective derivative in the coefficient variables. Their solution set is a smooth submanifold of dimension at most $N+6+1+1-9=N-1$, where the two additional dimensions beyond the isometry parameters are $c$ and the possible radius. Its projection into coefficient space has Lebesgue measure zero: in countably many relatively compact smooth coordinate charts, the projection is Lipschitz from a space of dimension at most $N-1$ into $\R^N$. Only the isometry, radius, level and coefficient variables are differentiated; the sample points on the continuous curve are fixed.

Call a pair consisting of a coefficient vector and a nine-tuple of parameter values \emph{exceptional} if some allowed isometry, radius and level satisfy all nine equations. This set is Borel. To see this, restrict the coefficients, translations and level to successively larger compact sets; the orthogonal matrices, parameter circle and allowed radii are already compact. The equations define a closed subset of each compact product, whose projection onto coefficients and parameter tuples is compact. Their countable union is the exceptional set.

For each tuple of distinct parameter values, the preceding dimension estimate makes its coefficient section null. Tuples with a repeated parameter form a null set in $(\R/\mathbb Z)^9$. Fubini's theorem now shows that, for almost every coefficient vector, the exceptional tuples have measure zero. A positive-measure level set on any one rigid image would have a ninth Cartesian power of positive measure, contradicting this conclusion.

There are only finitely many prescribed curves, together with the one radius family, so the coefficient vector can satisfy all these full-measure conditions. We choose such a vector for each coordinate and multiply the resulting polynomials by a smooth cutoff equal to one on the bounded range of $\mathcal F$. The vectors can be arbitrarily small, giving arbitrarily small $\Lip G$. If $\Lip G<1/2$, the contraction equation $x=y-G(x)$ gives a global inverse; the inverse function theorem makes it smooth. Both $F$ and $F^{-1}$ are $2$-Lipschitz, and the cutoff preserves the required level property on $\mathcal F$.

For any such closed level set $W$,
\begin{equation}\label{eq:wall}
 \lim_{\epsilon\downarrow0}\sup_{f\in\mathcal F}
  \lambda\{t:\dist(f(t),W)<\epsilon\}=0 .
\end{equation}
If this failed, there would be $\epsilon_m\downarrow0$ and, after taking a subsequence, $f_m\to f$ uniformly, with the displayed measures bounded below. Outside the null set $f^{-1}(W)$, the indicators of the neighborhoods along $f_m$ tend to zero. Dominated convergence gives a contradiction.
A coordinate slab $|F_i(x)-c|<r$ lies in the $2r$-neighborhood of $F_i^{-1}(c)$. Replace the $i$th coordinate of $F(x)$ by $c$ and apply the $2$-Lipschitz inverse.

\subsection{Nested boxes and collared PL balls}

Use a cubical grid of side $s$ in the $F$-coordinates, with $s<b/32$ and $2\sqrt3s<\tau$. A full cell is the inverse image of a closed grid box. Keep the finitely many full cells that miss $P$ and are contained in $\{\dist(\cdot,P)<2b\}$. Every point counted in \eqref{eq:annulus} belongs to one of these cells, by the diameter bound $2\sqrt3s$. Shrink the coordinate boxes concentrically by positive amounts small enough that the discarded slabs cost less than $\ell/4$ in parameter measure for every $f$. This is possible by \eqref{eq:wall} on the finitely many faces.

At each further stage bisect each side of each shrunken box, and shrink the eight resulting boxes into their interiors. The losses lie near the old outer faces and the new subdivision planes at their actual coordinate levels. Equation~\eqref{eq:wall} applies to every such level. Choose the widths so the sum of the losses at stages $2,3,\dots$ is less than $\ell/4$. With $C$ the intersection of the nested finite unions of inverse images, continuity of measure from above gives
\begin{equation}\label{eq:block}
 \lambda(f^{-1}(C))\ge\ell/2 \qquad (f\in\mathcal F).
\end{equation}
The closed cells at a given stage are disjoint, every child is in its parent's interior, and their diameters decrease geometrically.

For later use we thicken each cell to a collared PL ball. To do so, interpolate $G$ on finer uniform tetrahedral grids of a fixed shape-regular type, obtaining $G_\nu$. The uniform error is at most $\Lip G$ times the simplex mesh. On a simplex the gradient of the affine interpolant is bounded by a fixed constant times $\Lip G$, by the uniform inverse bound on the rescaled edge matrices. The same bound is global by restriction to line segments. Choose $\Lip G$ small enough at the outset that $\Lip G_\nu<1/2$. Thus $F_\nu=\id+G_\nu$ is a global PL homeomorphism, with both directions $2$-Lipschitz. Also $F_\nu^{-1}\to F^{-1}$ uniformly, by applying the inverse Lipschitz bound to the forward error.

For each finite level enlarge each shrunken coordinate box by a small positive margin and take its inverse image under one sufficiently accurate $F_\nu$. Choose the margins and error so that the new ball contains the old cell in its interior, stays inside the original parent cell for levels greater than one, and is disjoint from the other balls at its level. These choices are possible because the original finite families have strict containment and positive separation. The enlargements may have diameters bounded by a fixed multiple of the original diameters. Each has a PL chart extending across its boundary, namely $F_\nu^{-1}$ on a neighborhood of the enlarged box. The enlarged and original defining sequences have the same intersection since each enlarged level after the first lies inside the preceding original level. At the first level use a single $F_\nu$ for all cells and keep each coordinate enlargement strictly inside its full grid box. The corresponding full cells under this map still miss $P$ and lie in $\{\dist(\cdot,P)<2b\}$, by compactness and the strict original conditions. Write $Q_j$ for the first-level enlarged balls and $C_j=C\cap Q_j$.

\section{Matching nested families of PL balls}

Small disjoint cells give classical criteria for tame Cantor sets \cite{Bing,McMillan,Osborne}. The collar assumption below means that the PL chart of each closed ball extends to a neighborhood of it. This is the geometric control needed to shrink and move the balls relative to their parents. We include the relative construction and the convergence estimates because they will also preserve local polygonality away from the limiting set.

\begin{lemma}\label{lem:match}
Suppose $Q$ is a PL ball, and a nested defining sequence inside $Q$ consists of finite families of disjoint PL balls with extending cube charts. Suppose all child balls are strictly inside their parents, and maximum diameters are summable. Then for any nondegenerate straight segment in $\operatorname{int}Q$, there are PL homeomorphisms $L_m$ of $\R^3$ fixed off $\operatorname{int}Q$ with $L_m,L_m^{-1}$ converging uniformly to mutually inverse homeomorphisms. The limit carries a subset $T$ of the segment onto the defining-sequence intersection. The maps $L_m$ eventually agree on a neighborhood of each point outside $T$, so the limit is locally PL there.
\end{lemma}

\begin{proof}
Construct a model defining sequence from cubes centered along the segment. Inside each model parent, place the required number of child centers on its interior subsegment and choose the cubes disjoint, strictly inside the parent, and of diameter at most $2^{-n}$ at level $n$. The same construction starts the first level inside $Q$. To match level $n+1$ after matching level $n$, work in each target parent. The images of the model children are collared by the preceding ambient PL map. It therefore suffices to match two finite families of collared cubes in the parent interior, by a move supported in that interior.

First, a collared cube can be shrunk to an arbitrarily small parallelepiped in its own interior. Work in its extending PL chart. Take a center $v$ in the interior in an affine piece of the chart and an outer cube slightly larger than the given cube, homothetic about $v$, within the chart and disjoint from the other balls in the same family. Triangulate the cube boundary with a total order on its vertices. For each triangular face, the shell between two homothetic copies is linearly equivalent, after moving the origin to $v$, to
\[
 \{x\in\R^3:x_i\ge0,\quad a\le x_1+x_2+x_3\le b'\},
 \qquad 0<a<b'.
\]
With $A_i=ae_i$ and $B_i=b'e_i$, the ordered tetrahedra have vertex lists
\begin{equation}\label{eq:frustum}
 \FrustumTetrahedra .
\end{equation}
This is the usual ordered triangulation of a triangular shell. Its coverage can be seen from the increasing linear cuts
\[
 c_0=\frac{x_1+x_2+x_3}{b'},\quad
 c_1=\frac{x_1}{a}+\frac{x_2+x_3}{b'},\quad
 c_2=\frac{x_1+x_2}{a}+\frac{x_3}{b'},\quad
 c_3=\frac{x_1+x_2+x_3}{a}.
\]
On the shell, $c_0\le1\le c_3$. The regions $c_{k-1}\le1\le c_k$, for $k=1,2,3$, are the three tetrahedra in reverse order. For example, in the first region the last two barycentric weights are $x_2/b'$ and $x_3/b'$; the remaining weights are determined by their sum and by $a w_A+b'w_B=x_1$, and the two cut inequalities say precisely that they are nonnegative. The other regions follow by the same calculation. Consecutive regions meet on their common triangular face, while the first and third meet on the edge $A_1B_3$. Each side quadrilateral has diagonal $A_iB_j$ for $i<j$, giving compatible subdivisions across cones of the ordered boundary triangulation. The accompanying symbolic checker verifies these algebraic identities and the determinant signs.

Use the same triangulation for the shell with smaller inner radius and the original outer radius. The corresponding affine simplex maps give a PL homeomorphism fixing the outer boundary. On the inner cube use the homothety and outside the outer cube use the identity. Shrink the inner cube enough that it lies in the chosen affine piece of the chart. The image is then a small parallelepiped. The same construction can later be reversed to expand a target.

Choose temporary centers distinct from the source and target centers. Move the source centers first to the temporary centers and then to the targets, one at a time. For each move choose a polygonal path in the parent interior avoiding all other centers occupied at that step. An open connected set in $\R^3$ stays path connected after deleting finitely many points, by a small polygonal perturbation. The finitely many compact paths have a common positive clearance from the parent boundary and their respective forbidden centers.

Shrink both families by separate maps to small parallelepipeds of a common scale. Each short translation $w$ along a path is realized by $x\mapsto x+\phi(x)w$. Use a PL cutoff equal to one on a cube containing the moving shape and zero outside a larger cube. Take all larger cubes to have a common radius smaller than a quarter of the clearance. The other shrunken shapes miss the support if their diameters are small enough. Using translates of one cutoff gives a uniform Lipschitz bound for the cutoff, so subdividing the paths makes $|w|\Lip\phi<1$ for every step. These maps are PL homeomorphisms by contraction and move the entire shrunken shape by the prescribed translations.

At each destination choose an orientation-preserving linear map between the centered source and target parallelepipeds, using a cube symmetry to choose the orientation. The map depends only on the shapes before their common rescaling. Fix a path to it from the identity in $\mathrm{GL}^+(3)$, then choose the common scale small enough that all intermediate shapes lie in a cube whose larger concentric cube misses the other occupied balls and the parent boundary. Subdivide the path so the successive linear increments are close to the identity. Extend each increment by prescribing it on the inner cube, the identity on the outer boundary, and interpolating on a fixed triangulation of the shell. The PL displacement has Lipschitz bound a fixed constant times the norm of the increment minus the identity, so each extended map is a homeomorphism by contraction. Compose the source shrink, transport and shape adjustment, and inverse target shrink. This matches the families relative to the parent boundary.

Perform the finite moves independently in the disjoint target parents. The forward change is at most the maximum target parent diameter. For the inverse change, the preimages under both maps of a point in a modified target parent lie in its common model parent, so the bound is the maximum model parent diameter. Both bounds are summable. The two uniform limits are inverse by continuity and the composition identities. Each matched parent is preserved as a set by all later moves, so the limiting homeomorphism maps the model intersection onto the desired intersection. Outside the model intersection every point has an open neighborhood missing a finite level of the model parents. Subsequent maps agree there, so the limit is locally PL on that complement.
\end{proof}

\section{Disjoint attachment and diameter control}

\begin{lemma}\label{lem:attach}
Let $Z\subset P$ be closed with dense complement in $P$, and suppose that $P$ is locally polygonal at every point of $P\setminus Z$. The first-level balls $Q_j$ admit disjoint open neighborhoods $V_j$, each of diameter at most $32b$ and contained in the $32b$-neighborhood of $P$, and PL embeddings $\chi_j:D\to V_j$ of the box
\[
 D=[-1,2]\times[-1,1]^2 .
\]
The neighborhoods contain $Q_j$ and miss $Z$. Each chart satisfies
\[
 \chi_j^{-1}(P)=J=\{(0,y,0):|y|\le1\},
\]
and $\chi_j([0,1]\times\{(0,0)\})$ contains an interior straight segment of $Q_j$.
\end{lemma}

\begin{proof}
Use the first-level PL grid coordinates. Pick a point $q_j\in\operatorname{int}Q_j$ and an attachment point $p_j$ in a locally straight piece of $P\setminus Z$, with $|q_j-p_j|<3b$. This is possible since the full cell in the original coordinates containing $Q_j$ is within $2b$ of $P$ and locally straight points of $P\setminus Z$ are dense in $P$. Choose the $p_j$ distinct. A cell containing $p_j$ has no $Q_i$ in its interior, since every full cell containing a $Q_i$ misses $P$.

Join $p_j$ to a vertex of its grid cell, then use a coordinate-monotone grid edge path to a vertex of the full cell containing $Q_j$. Enter $Q_j$ through that cell and continue in its interior. In grid coordinates the entire route can be taken in the coordinate box between $F_\nu(p_j)$ and $F_\nu(q_j)$ padded by $s$ in each direction. Indeed the start and end moves lie within their respective full cells, and a monotone edge path stays between its two vertices coordinatewise. Thus every point of the route, and every point of $Q_j$, is at coordinate distance at most
\[
 |F_\nu(q_j)-F_\nu(p_j)|+\sqrt3s <6b+\sqrt3s
\]
from the attachment. The inverse Lipschitz bound puts them in $B(p_j,13b)$.

The grid route lies in a connected open corridor inside $B(p_j,14b)$ missing all $Q_i$ for $i\ne j$. Indeed it has positive clearance from these balls on the grid skeleton and in the start and target cells. Fix pairwise disjoint short straight stubs inside the corridors, one perpendicular to $P$ at each $p_j$ and one in the interior of each $Q_j$. The first meets $P$ only at $p_j$. The free endpoints of the stubs can be joined in the corridor minus $P$. To see path connectedness of that complement, map the tame circle to a polygon by an ambient homeomorphism. Its image corridor is open and connected, and removing finitely many line segments leaves a path connected set. For the last assertion one takes a polygonal path in the open set, subdivides it, and perturbs its free vertices to miss the finitely many segments. Pull back a path and take a polygonal path with the same endpoints in the open complement in the original coordinates.

The intervening paths have positive clearance from $P$ and the other target balls. Subdivide so each intervening segment has a free vertex and allow independent small variations of those vertices, with the stubs fixed. For two nonadjacent intervening segments, coplanarity of their four endpoints is a nontrivial polynomial condition, since each segment has at least one free endpoint and any fixed endpoints are distinct. For an intervening segment with endpoints $u,v$, with $u$ free, meeting a fixed stub at $w\ne v$ requires $u=v+(w-v)/t$ for $0<t\le1$. For fixed $v$ this is a null set of $u$, by restricting to $t\ge1/k$ and taking the union of Lipschitz images of parameter rectangles. The case $w=v$ is null if $v$ is movable and is excluded by the disjoint stub choices if $v$ is fixed, except for the prescribed adjacencies. At such adjacencies, and between adjacent intervening segments, exclude collinearity by varying a free vertex. The stubs are already pairwise disjoint. Fubini and these finitely many exclusions give simple, pairwise disjoint arcs meeting $P$ only at their attachments. The perturbations can be made within the original open constraints.

Each arc together with its ball is disjoint from every other such union, since the corridors avoid the other balls. Take disjoint small open neighborhoods $V_j\subset B(p_j,16b)$ of these compact unions, meeting $P$ only along a locally straight interval about $p_j$. The unions miss the closed set $Z$, so the neighborhoods can be chosen disjoint from $Z$. Thus $\diam V_j\le32b$.

Round the finitely many corners inside the neighborhoods, keeping the straight portions fixed, and extend slightly past each endpoint within its own neighborhood. Near $p_j$ the extension is along the perpendicular straight line. Take a smooth regular parametrization $u(x)$ of the extended arc for $-1\le x\le2$, with $x=0$ at $p_j$, and an interior straight piece in $Q_j$ at parameters in $(0,1)$. The parametrization can be affine on short intervals about the marked straight pieces. A small smooth tube is
\[
 (x,y,z)\longmapsto u(x)+\epsilon\bigl(y n_1(x)+z n_2(x)\bigr),
\]
using a smooth orthonormal normal frame constant on the two affine pieces. Near $x=0$ take $n_1$ along the polygonal edge. For small $\epsilon>0$ this is an embedding by the tubular neighborhood theorem applied to the extended arc \cite[Ch.~4]{Hirsch}. Choose $\epsilon$ small enough that the image of $J$ lies in the locally straight piece of $P$. In the affine strip about $x=0$, the preimage of $P$ is exactly $J$. Outside a smaller strip, the axis has positive distance from $P$, so the tube can be chosen to miss $P$ there.

Choose two closed strips strictly inside the affine regions of the tube, one about $x=0$ and the other along the straight piece inside $Q_j$. Use triangulations with their boundary planes among the mesh planes. Such shape-regular triangulations are obtained by subdividing the finitely many fixed $x$-intervals, and the two transverse intervals, with mesh lengths comparable to one another and subdividing each resulting box by an ordered tetrahedral triangulation. The affine interpolant of the tube agrees exactly on the two strips. Its error tends to zero in Lipschitz norm, by uniform continuity of the derivative and the inverse edge-matrix bound for the mesh simplices. The tube has a uniform positive lower Lipschitz bound. For close pairs in the convex box, expand at one endpoint with remainder bounded by the modulus of continuity of the derivative times the pair distance, and use the uniform positive lower singular value. For pairs separated by a fixed positive distance, use compactness and injectivity. An interpolant with Lipschitz error below this lower bound is therefore an embedding. Uniform closeness also keeps it inside $V_j$ and disjoint from $P$ on the compact complement of the interior of the first strip. The second affine strip supplies the straight segment for the model cubes of Lemma~\ref{lem:match}.
\end{proof}

\section{A one-step detour}\label{sec:detour}

Fix $P$, $Z$, $b$, and $\mathcal F$ as above. If $\mathcal F$ is empty, use the identity for all the maps below and put $S=P$. Otherwise apply Lemma~\ref{lem:match} inside each $Q_j$ with the straight segment supplied by Lemma~\ref{lem:attach}. Write $L_{j,m}$ for its approximants and $L_j$ for their limits. Since each $Q_j$ misses $P$, these maps fix $P$. In the chart put $I=[0,1]\times\{(0,0)\}$ and
\[
 A_j=L_j(\chi_j(I)).
\]
Then $C_j\subset A_j$, so $P\cup\bigcup_j A_j$ meets every member of $\mathcal F$ by \eqref{eq:block}.

Let $f_\delta$ be the piecewise-linear interpolation through
\[
 \DetourKnots,\qquad 0<\delta<\DetourDeltaMax .
\]
For $\rho=\max(|y|,|z|)$ set
\[
 g_\delta(x,y,z)=\bigl(\min\{x,f_\delta(x)+2\rho\},y,z\bigr).
\]
The slopes of $f_\delta$ on the three intervals are $1-\delta$, $\delta$ and $2$, all positive. The endpoint values and the inequalities $0\le x-f_\delta(x)\le1$ and $\|f_\delta-f_0\|_\infty\le\delta$ follow by checking the knots. Each fiber map is the minimum of two strictly increasing functions, with fixed endpoints, hence is a homeomorphism of $[-1,2]$. On the transverse boundary $\rho=1$ the minimum is $x$. Thus $g_\delta$ is a boundary-fixing PL homeomorphism of $D$, and $g_0$ is its continuous uniform limit. These formulas are also checked by the accompanying program. For $g_\delta^{-1}(J)$ one has $z=0$. If $2|y|\ge\delta$, the fiber function vanishes at $x=0$. Otherwise the zero is positive and lies on the affine interval $[0,1]$. The verified interpolation data give the graph
\[
 z=0,\qquad x=\max(0,1-2|y|/\delta).
\]
It converges in Hausdorff distance to $J\cup I$. The homotopy multiplying the graph's $x$ coordinate by $u\in[0,1]$ stays within distance $\delta$ of the graph. Indeed, write $q_\delta(y)=\max(0,1-2|y|/\delta)$. A moving point has coordinates $(u q_\delta(y),y,0)$. If $q_\delta(y)>0$, choose $y'$ with the same sign as $y$ (either sign when $y=0$) and $|y'|=\delta(1-uq_\delta(y))/2$. The final graph contains $(u q_\delta(y),y',0)$, and $|y'-y|\le\delta/2$. Points with $q_\delta(y)=0$ are fixed. Figure~\ref{fig:detour} shows the graph and its limit.

\begin{figure}[htbp]
\centering
\includegraphics[width=.82\textwidth]{figures/detour.pdf}
\caption{The detour in the plane $z=0$. Left: $g_\delta^{-1}(J)$ for $\delta=0.4$. Right: its Hausdorff limit $J\cup I$. As $\delta$ decreases, the two sloping segments approach the horizontal interval $I$.}
\label{fig:detour}
\end{figure}

Take $\delta_m\downarrow0$. In each chart conjugate $g_{\delta_m}^{-1}$ by the chart map, extend by the identity, then conjugate by $L_{j,m}$. The transported map fixes the chart boundary, so extension by the identity is PL on a common subdivision. The $L_{j,m}$ preserve $V_j$ and fix $P$. The supports are disjoint, so their composition defines a compactly supported PL homeomorphism $h_m$ fixing $Z$ pointwise. Both $h_m$ and its inverse move points by at most $C_0b$, for $C_0=32$, and have support in the $C_0b$-neighborhood of $P$. Inverses converge uniformly to a continuous map, by the uniform limit of $g_{\delta_m}$ and the uniform limits in both directions of $L_{j,m}$. Also
\begin{equation}\label{eq:hausdorff}
 h_m(P)\longrightarrow S:=P\cup\bigcup_j A_j
 \quad\text{in Hausdorff distance}.
\end{equation}
The graph homotopies give a homotopy from the parametrization of $P$ to its image under $h_m$, whose trace, the union of its images over all times, lies within distance $\epsilon_m\to0$ of $h_m(P)$. Indeed they preserve the chart parameter $y$, fix the two boundary endpoints of $J$, and agree with the identity on the rest of $P$. The trace estimate follows from the chart estimate and the equicontinuity of $L_{j,m}$, which follows from their uniform convergence. The Hausdorff error and this trace error can be bounded by the same $\epsilon_m$. For a test curve $C$ kept fixed while $P$ moves, the uniform bound is
\begin{equation}\label{eq:propagate}
 \dist(h_m(P),C)\le\epsilon_m
 \qquad (C\in\mathcal F).
\end{equation}
Indeed each such $C$ hits $P\cup\bigcup_j A_j$, and the Hausdorff estimate is independent of $C$.

\section{Iteration}

The constant $C_0=32$ records the neighborhood diameter in Lemma~\ref{lem:attach}; its precise value is not important. The fractions used below leave room for the errors of two moving components. The same choice of scales works for both theorems. Start with $H_0=\id$, a curve $P_0$, and $b_0>0$. Put $P_n=H_n(P_0)$. At stage $n$, form the one-step candidates $H_{n+1,m}=h_m\circ H_n$ using $P_n,b_n$ and the family for that stage. The inverses of the candidates are equicontinuous. Indeed $h_m^{-1}$ converges uniformly to a continuous map with fixed bounded support, and $H_n^{-1}$ is uniformly continuous. Choose $0<b_{n+1}\le 2^{-n-1}$ so that changing the input of any candidate inverse by at most $C_0b_{n+1}$ changes its output by at most $2^{-n-1}$. Next choose $m$ so large that the trace bound and Hausdorff error from Section~\ref{sec:detour} are at most $\epsilon_m<b_{n+1}/3$. Set $H_{n+1}=H_{n+1,m}$. The common modulus is needed because the eventual choice of $m$, and hence of the local width $\delta_m$, depends on $b_{n+1}$. Choosing the scale first gives the inverse estimate below without a circular dependence.

Now $\|H_{n+1}-H_n\|_\infty\le C_0b_n$. At the next stage the displacement bound for the inverse step gives
\[
 \|H_{n+2}^{-1}-H_{n+1}^{-1}\|_\infty\le 2^{-n-1}.
\]
The summable bounds give uniform limits in both directions, mutually inverse by continuity and composition. The displacement and support bounds put all supports in a fixed ball since $\sum_n b_n<\infty$. Denote the limiting compactly supported homeomorphism by $H$.

\section{Congruent copies}\label{sec:congruent}

\subsection{A permanent set of positive volume}

We now construct a positive-volume Cantor set $E$ that will be fixed pointwise by every later deformation. Take a closed cube $Q$ with a straight interval in its interior. In a smaller interior cube construct $E$ as a product of three copies of a positive-length Cantor set. In one dimension, at stage $n\ge1$ retain two equal closed subintervals strictly inside each parent, separated by a positive gap, with total length $(1-2^{-n-1})$ times the parent length. The infinite product of these length factors is at least $1-\sum_{n\ge1}2^{-n-1}=1/2$, by the same inequality for each finite product. Each child has at most half the parent length. The threefold product thus has positive volume and a defining sequence of cubical balls strictly nested with summable diameters.

Apply Lemma~\ref{lem:match} in $Q$ using the given straight interval. Its limiting homeomorphism carries a model Cantor subset of the interval onto $E$. Take a polygonal unknot whose intersection with $Q$ is a straight segment containing the model interval, and apply that homeomorphism to obtain $P_0$. The curve is tame, contains $E$, and is locally polygonal off $E$ by the stabilization assertion in Lemma~\ref{lem:match}. The complement of $E$ is dense in $P_0$ because the model Cantor set has empty interior in the original curve. The homeomorphism is compactly supported, so the Alexander trick gives an ambient isotopy and $P_0$ is an unknot.

\subsection{The relative placement bound}

Let $P$ be a tame stage curve containing $E$, with $P\setminus E$ dense in $P$ and locally polygonal there. Write $\operatorname{vol}$ for Lebesgue volume. By second countability, countably many polygonal neighborhoods cover $P\setminus E$, so $\operatorname{vol}(P)=\operatorname{vol}(E)>0$. By outer regularity choose an open neighborhood $W\supset P$ with $\operatorname{vol}(W)<2\operatorname{vol}(E)$. If an isometry $g$ satisfies $gE\subset W$, then $E\cup gE\subset W$ and
\[
 \operatorname{vol}(E\cap gE)
 \ge 2\operatorname{vol}(E)-\operatorname{vol}(W)>0.
\]
Thus the two copies of $E$ meet, and the corresponding curves meet at every later stage.

Use $Z=E$ and take as the test family the parametrized images of $P$ under
\begin{equation}\label{eq:relativefamily}
 \mathcal G(P,b)=\{g\text{ a Euclidean isometry}:\dist(P,gP)\le b,\ gE\cap W^c\ne\varnothing\}.
\end{equation}
The translation bound in Section~\ref{sec:blocking} confines these isometries to a compact parameter set. The conditions are closed there: witnesses $p,q\in P$ and $e\in E$ for $|p-gq|\le b$ and $ge\in W^c$ range over compact sets. Thus $\mathcal G(P,b)$ is compact, as is its image in the space of parametrized curves with the uniform topology. Each $gP$ in the family has a point of $gE$ outside $W$, so $gP\not\subset P$. The curve $P$ is fixed in the coefficient argument of Section~\ref{sec:blocking}. With the sample times fixed, the sampled points depend smoothly on the isometry parameters.

Apply the detour to this family. All $h_m$ fix $E$ pointwise. The curves $P_m'=h_m(P)$ retain the stage properties, since a PL homeomorphism preserves local polygonality and $h_m(P\setminus E)=P_m'\setminus E$. The compact Hausdorff limit $S$ from \eqref{eq:hausdorff} contains $P$ and meets every $gP$ in the test family. If $g\in\mathcal G(P,b)$, a point of $S\cap gP$ belongs to both $S$ and $gS$. Consequently
\begin{equation}\label{eq:pair}
 \dist(P_m',gP_m')\le
 d_{\mathrm H}(P_m',S)+d_{\mathrm H}(gP_m',gS)
 =2d_{\mathrm H}(P_m',S)\le 2\epsilon_m ,
\end{equation}
where $d_{\mathrm H}$ is Hausdorff distance. The factor $2$ is the sum of the two Hausdorff errors. For every other isometry with $\dist(P,gP)\le b$, we have $gE\subset W$, and $E\cap gE\subset P_m'\cap gP_m'$ gives distance zero. Thus \eqref{eq:pair} holds for every isometry with $\dist(P,gP)\le b$.

\subsection{Proof of Theorem~\ref{thm:congruent}}\label{sec:link-obstruction}

Use the iteration with $b_0>2\diam P_0$ and the family \eqref{eq:relativefamily} at stage $n$. All stage curves are tame and retain the required properties. The limit $K=H(P_0)$ contains $E$ and is a tame unknot, since $H$ is a compactly supported ambient homeomorphism. If $\dist(P_n,gP_n)\le b_n$ for any stage and any isometry $g$, then \eqref{eq:pair} gives $\dist(P_{n+1},gP_{n+1})<b_{n+1}$. This propagates at all later stages. Passing to the limit gives $\dist(K,gK)=0$, and compactness yields $K\cap gK\ne\varnothing$.

Now let $g_1K,\ldots,g_kK$ be pairwise disjoint. Apply the preceding implication to each relative isometry $g_i^{-1}g_j$. At every stage $n$ this gives
\[
 \dist(g_iP_n,g_jP_n)>b_n \qquad(i\ne j).
\]
Apply the one-step homotopies simultaneously to the copies. At the step from $n$ to $n+1$, their traces stay within $\epsilon_m<b_{n+1}/3$ of the respective $g_iP_{n+1}$, so distinct traces are disjoint. For a sufficiently large $n$, the straight homotopies of $g_iH_n|_{P_0}$ to $g_iH|_{P_0}$ also have disjoint traces across components, by uniform convergence and the positive minimum separation of the finite collection of final copies. These homotopies give a link homotopy between the placed copies of $K$ and the placed copies of $P_0$.

The stage-zero copies lie in pairwise disjoint balls of radius $\diam P_0$ centered at any chosen point on each respective copy, by the bound on $b_0$. Interpolating the parametrizations to small circles inside those convex balls gives a link homotopy to an unlink. For three-component links with zero pairwise linking numbers, Milnor's triple linking number is an integer invariant under link homotopy \cite{Milnor}. The unlink has invariant zero, while the Borromean link has invariant of absolute value one \cite[Sec.~5]{Milnor}; see also the explicit surface calculation in \cite{MellorMelvin}. Its sign depends on the ordering and orientations of the components. Thus the Borromean link cannot occur. A reflection of a link homotopy to the unlink is also a link homotopy to the unlink, so the obstruction applies equally to a reflected Borromean link.

\subsection{An explicit Borromean representative}\label{sec:model}

The formal obstruction uses the following instance of the three perpendicular ovals described by Gunn and Sullivan \cite[Sec.~1]{GunnSullivan}. For $t\in\R/(2\pi\mathbb Z)$, write
\begin{equation}\label{eq:borromean-model}
 \begin{aligned}
  B_1(t)&=(2\cos t,\sin t,0),\\
  B_2(t)&=(0,2\cos t,\sin t),\\
  B_3(t)&=(\sin t,0,2\cos t).
 \end{aligned}
\end{equation}
Here is a direct identification of this representative with the usual Borromean link. Let $D_i$ be the filled planar ellipse bounded by $B_i$. Their pairwise intersections are
\[
 D_1\cap D_2=\{(0,y,0):|y|\le1\},\quad
 D_2\cap D_3=\{(0,0,z):|z|\le1\},\quad
 D_3\cap D_1=\{(x,0,0):|x|\le1\}.
\]
The first segment is properly embedded in $D_1$ and contained in the interior of $D_2$; the other two have the same property cyclically. Thus each disc contains one proper intersection arc and one interior intersection arc, and the three discs have the single triple point $0$ (Figure~\ref{fig:discs}). The boundary curves are disjoint. Howards' classification of this configuration \cite[Lemma~2.2]{HowardsConvex} identifies their union, up to ambient isotopy, with the Borromean rings. This identifies the explicit model geometrically, independently of the integral calculation below.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/discs.pdf}
\caption{The three spanning discs, each drawn in its own coordinate plane. In each disc the vertical intersection segment joins two boundary points, while the horizontal intersection segment lies in the interior. All three pairwise intersections meet at the origin in space.}
\label{fig:discs}
\end{figure}

\section{Prescribed test curves}\label{sec:companions}

To prove Theorem~\ref{thm:block}, start the iteration with the prescribed $P_0,M,b_0$, use $Z=M$, and take all test curves at distance at most $b_n$ from $P_n$ at stage $n$. The fixed pair of marked points keeps $\diam P_n>D_*$. The stage curves remain polygonal because each $h_m$ is PL. If $\dist(P_n,C)\le b_n$ for some test curve $C$, then \eqref{eq:propagate} gives $\dist(P_{n+1},C)<b_{n+1}$ and the same bound propagates at all later stages. Uniform convergence gives $\dist(K,C)=0$ and hence $K\cap C\ne\varnothing$, proving part~1. A test curve disjoint from $K$ therefore has $\dist(P_n,C)>b_n$ for every $n$. For any finite union $U$ disjoint from $K$, the one-step homotopies avoid $U$, since their traces stay within $b_{n+1}/3$ of $P_{n+1}$. For all sufficiently large $n$ the straight homotopy of $H_n|_{P_0}$ to $H|_{P_0}$ avoids $U$, by uniform convergence and the positive distance from $K$ to $U$. Concatenating with the finitely many preceding homotopies proves part~2.

\begin{samepage}
\section{Regularity of the constructed curve}

\begin{proposition}\label{prop:regularity}
Suppose the test family of Theorem~\ref{thm:block} includes a nonempty radius band. For every radius $r$ in the band the resulting curve $K$ satisfies
\[
 \mathcal H^2(K)\ge \frac{\pi b_0^3}{24r},
\]
where $\mathcal H^2$ is normalized to agree with area on planes. Equivalently,
$\mathcal H^2_{\rm diam}(K)\ge b_0^3/(6r)$ when the covering cost is the unnormalized sum of squared diameters. In particular, $K$ has positive two-dimensional Hausdorff measure and infinite length.
\end{proposition}
\end{samepage}

\begin{proof}
Fix a radius-$r$ circle $C$ through $p\in P_0$. Since $p+v\in C+v$, part~1 implies that $C+v$ meets $K$ whenever $|v|<b_0$. Thus $K-C$ contains the open ball $B(0,b_0)$.

Choose coordinates with $C$ centered at the origin in the horizontal plane. Let $D$ be a nonempty set of diameter $d\le r$ and choose $a\in D$. The horizontal projection of $D-C$ lies in the annulus centered at the horizontal projection of $a$, with radii $r-d$ and $r+d$. Its vertical coordinate lies in $[a_3-d,a_3+d]$. Its outer volume is therefore at most $2d\pi((r+d)^2-(r-d)^2)=8\pi rd^2$. For any countable cover of $K$ by sets $D_i$ of diameters $d_i\le r$, countable subadditivity gives
\[
 \frac{4\pi}{3}b_0^3\le 8\pi r\sum_i d_i^2.
\]
Taking the infimum over covers and letting the diameter cutoff tend to zero gives $\mathcal H^2_{\rm diam}(K)\ge b_0^3/(6r)$. Multiplication by $\pi/4$ gives the stated area-normalized bound. A finite-length curve has zero two-dimensional Hausdorff measure, by covering the image of its arclength parametrization by images of short intervals.
\end{proof}

\section*{Formal verification and accompanying files}

The accompanying Lean~4 development \cite{Lean}, using Mathlib \cite{Mathlib}, contains declarations for Theorems~\ref{thm:congruent} and~\ref{thm:block}, Corollary~\ref{cor:cook}, and the positivity and infinite-length conclusions of Proposition~\ref{prop:regularity}. The explicit lower bound in that proposition is proved in this paper but is not part of the Lean theorem. The formal development follows the same construction, with some different local proofs:
\begin{itemize}
\item For congruent copies it uses straight pieces of the stage curve and a quadratic coordinate perturbation. Section~1.1 gives the more general nine-point argument, needed for prescribed continuous test curves.
\item Cubes are shrunk by small affine displacements restricted to their collars, and attachment charts are made by supported PL translations. Sections~2 and~3 instead use the shell triangulation and a smooth tube followed by PL approximation.
\item The frustum and signed-word calculations are checked separately. The main Lean theorem does not depend on either calculation.
\end{itemize}

For clarity, the analytic obstruction used in Lean is an endpoint identity for a specified smoothed surface integral. General integral and generalized Gauss-map approaches to triple linking are developed by DeTurck and coauthors \cite{DeTurck,DeTurck2}; the accompanying \texttt{TripleGauss.lean} records their generalized Gauss map as a separate construction. The endpoint argument used here is specified as follows.

Suppose $f_i(t,s)$ were a smooth link homotopy from the ordered ellipses \eqref{eq:borromean-model} to three constant loops. Choose a smooth nonnegative product kernel $\rho(x)=\eta(x_1)\eta(x_2)\eta(x_3)$, with $\int\eta=1$ and sufficiently small support. If $n_i$ is the oriented unit normal of $D_i$, define
\[
 \begin{aligned}
 A_i(0,x)&=\int_{D_i}\rho(x-y)n_i\,dS_y,\\
 A_i(t,x)&=A_i(0,x)+\int_0^t\int_0^{2\pi}
  \rho(x-f_i(u,s))\bigl(\partial_u f_i(u,s)\times\partial_s f_i(u,s)\bigr)\,ds\,du,\\
 T(t)&=\int_{\R^3} A_1(t,x)\cdot\bigl(A_3(t,x)\times A_2(t,x)\bigr)\,dx.
 \end{aligned}
\]
The kernel is chosen small enough both for the separation of the moving components and for the initial disc--boundary clearances. The formal proof obtains $T(1)=T(0)$ by integration by parts, using closed pullbacks on the other components, the initial cyclic disc geometry and the constant terminal loops. It computes $T(0)=-1$ with the displayed ordering and orientations, and $T(1)=0$ because the terminal potentials are curl free. This contradiction is the checked obstruction. No identification of this expression with Milnor's invariant for arbitrary links is asserted.

To apply the obstruction to a continuous link homotopy from the model to an unlink, contract the terminal split circles inside their disjoint balls. After making the homotopy constant on time collars, relative smooth approximation \cite[Ch.~2]{Hirsch} keeps the smooth endpoint maps fixed. Compactness gives a uniform positive separation of distinct components, so a sufficiently close approximation remains a link homotopy. The ambient-isotopy identification of the ellipse model in Section~\ref{sec:model} is the cited topological bridge to the usual Borromean rings; the Lean definition uses the ellipses themselves.

\noindent\textbf{Data availability.} The \href{https://zenodo.org/records/24175702/files/cook_borromean_verification_v2.zip?download=1}{verification archive} contains the \LaTeX\ source, figure sources, two symbolic certificates and their Python checker, which uses SymPy \cite{Sympy}. The checker covers the shell subdivision and the local detour formulas; it does not check the global topological argument. The Lean source is supplied in a \href{https://zenodo.org/records/24175702/files/lean_cook-borromean-v2.zip?download=1}{separate archive}, with Lean~4.24.0 and Mathlib pinned. Its \texttt{PROOF\_GUIDE.txt} gives build and axiom-audit commands and a map to this paper. Both archives contain \texttt{VERIFICATION\_STATUS.txt} recording the checks run for this revision and \texttt{SHA256SUMS.txt} identifying their contents. The original archives are available on \href{https://zenodo.org/records/24175702}{Zenodo}. The \href{https://palomar-registry.org/entry?id=PALOMAR-2026-12-24-000255&version=1}{Palomar record} links to the verified Lean revision.

\medskip
\noindent\textbf{Use of AI tools.} The research, the programs and a draft of this paper were developed
with the assistance of AI models. The main AI contributions to the proof came from
GPT-6.1 Sol and GPT-6 Astra. The author is responsible for the content.


\begin{thebibliography}{99}
\raggedright
\bibitem{Alexander} J.~W. Alexander, \emph{On the deformation of an $n$-cell}, Proc. Natl. Acad. Sci. USA \textbf{9} (1923), 406--407, \href{https://doi.org/10.1073/pnas.9.12.406}{doi:10.1073/pnas.9.12.406}.
\bibitem{Bing} R.~H. Bing, \href{https://msp.org/pjm/1961/11-2/pjm-v11-n2-p04-p.pdf}{\emph{Tame Cantor sets in $E^3$}}, Pacific J. Math. \textbf{11} (1961), 435--446, \href{https://doi.org/10.2140/pjm.1961.11.435}{doi:10.2140/pjm.1961.11.435}.
\bibitem{Borsuk} K. Borsuk, \emph{An example of a simple arc in space whose projection in every plane has interior points}, Fund. Math. \textbf{34} (1947), 272--277, \href{https://doi.org/10.4064/fm-34-1-272-277}{doi:10.4064/fm-34-1-272-277}.
\bibitem{Cobb} J. Cobb, \emph{Raising dimension under all projections}, Fund. Math. \textbf{144} (1994), 119--128, \href{https://doi.org/10.4064/fm-144-2-119-128}{doi:10.4064/fm-144-2-119-128}.
\bibitem{Cook} Matthew Cook, \emph{Borromean ring links}, personal webpage (1998), \url{https://www.paradise.caltech.edu/~cook/Workshop/Math/Borromean/Borrring.html} (accessed 12 November 2026).
\bibitem{Lean} L. de Moura and S. Ullrich, \emph{The Lean 4 theorem prover and programming language}, Automated Deduction---CADE 28, Lecture Notes in Computer Science \textbf{12699}, Springer, 2021, pp.~625--635, \href{https://doi.org/10.1007/978-3-030-79876-5_37}{doi:10.1007/978-3-030-79876-5\_37}.
\bibitem{DeTurck} D. DeTurck, H. Gluck, R. Komendarczyk, P. Melvin, C. Shonkwiler, and D.~S. Vela-Vick, \emph{Triple linking numbers, ambiguous Hopf invariants and integral formulas for three-component links}, Mat. Contemp. \textbf{34} (2008), 251--283, \href{https://arxiv.org/abs/0901.1612}{arXiv:0901.1612}.
\bibitem{DeTurck2} D. DeTurck, H. Gluck, R. Komendarczyk, P. Melvin, H. Nuchi, C. Shonkwiler, and D.~S. Vela-Vick, \emph{Generalized Gauss maps and integrals for three-component links: toward higher helicities for magnetic fields and fluid flows, Part~2}, Algebr. Geom. Topol. \textbf{13} (2013), 2897--2923, \href{https://doi.org/10.2140/agt.2013.13.2897}{doi:10.2140/agt.2013.13.2897}, \href{https://arxiv.org/abs/1207.1793}{arXiv:1207.1793}.
\bibitem{FreedmanSkora} M.~H. Freedman and R. Skora, \emph{Strange actions of groups on spheres}, J. Differential Geom. \textbf{25} (1987), 75--98, \href{https://doi.org/10.4310/jdg/1214440725}{doi:10.4310/jdg/1214440725}.
\bibitem{Frolkina} O. Frolkina, \emph{On projections of a compact set in $\mathbb R^N$ under the action of a typical ambient homeomorphism}, \href{https://arxiv.org/abs/2606.00639}{arXiv:2606.00639}, 2026.
\bibitem{GunnSullivan} C. Gunn and J.~M. Sullivan, \href{https://archive.bridgesmathart.org/2008/bridges2008-63.html}{\emph{The Borromean Rings: A Video about the New IMU Logo}}, Proceedings of Bridges 2008, pp.~63--70.
\bibitem{Hirsch} M.~W. Hirsch, \emph{Differential topology}, Graduate Texts in Mathematics \textbf{33}, Springer-Verlag, New York, 1976, \href{https://doi.org/10.1007/978-1-4684-9449-5}{doi:10.1007/978-1-4684-9449-5}.
\bibitem{HowardsConvex} H.~N. Howards, \href{https://users.wfu.edu/howards/papers/convexjktr.pdf}{\emph{Convex Brunnian links}}, J. Knot Theory Ramifications \textbf{15} (2006), no.~9, 1131--1140, \href{https://doi.org/10.1142/S0218216506005020}{doi:10.1142/S0218216506005020}.
\bibitem{Howards} H.~N. Howards, \emph{Forming the Borromean rings out of arbitrary polygonal unknots}, J. Knot Theory Ramifications \textbf{22} (2013), no.~14, 1350083, \href{https://doi.org/10.1142/S0218216513500831}{doi:10.1142/S0218216513500831}, \href{https://arxiv.org/abs/1406.3370}{arXiv:1406.3370}.
\bibitem{Mathlib} The mathlib Community, \emph{The Lean mathematical library}, Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020), ACM, 2020, pp.~367--381, \href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/3372885.3373824}.
\bibitem{McMillan} D.~R. McMillan, Jr., \emph{Taming Cantor sets in $E^n$}, Bull. Amer. Math. Soc. \textbf{70} (1964), 706--708, \href{https://doi.org/10.1090/S0002-9904-1964-11177-0}{doi:10.1090/S0002-9904-1964-11177-0}.
\bibitem{MellorMelvin} B. Mellor and P. Melvin, \emph{A geometric interpretation of Milnor's triple linking numbers}, Algebr. Geom. Topol. \textbf{3} (2003), 557--568, \href{https://doi.org/10.2140/agt.2003.3.557}{doi:10.2140/agt.2003.3.557}.
\bibitem{Sympy} A. Meurer et al., \emph{SymPy: symbolic computing in Python}, PeerJ Computer Science \textbf{3} (2017), e103, \href{https://doi.org/10.7717/peerj-cs.103}{doi:10.7717/peerj-cs.103}.
\bibitem{Milnor} J. Milnor, \emph{Link groups}, Ann. of Math. (2) \textbf{59} (1954), 177--195, \href{https://doi.org/10.2307/1969685}{doi:10.2307/1969685}.
\bibitem{Osborne} R.~P. Osborne, \emph{Embedding Cantor sets in a manifold. I. Tame Cantor sets in $E^n$}, Michigan Math. J. \textbf{13} (1966), 57--63, \href{https://doi.org/10.1307/mmj/1028999480}{doi:10.1307/mmj/1028999480}.
\bibitem{Osgood} W.~F. Osgood, \emph{A Jordan curve of positive area}, Trans. Amer. Math. Soc. \textbf{4} (1903), 107--112, \href{https://doi.org/10.2307/1986455}{doi:10.2307/1986455}.
\end{thebibliography}
\end{document}